\documentclass[11pt,letterpaper]{article}
\usepackage[letterpaper,margin=1.02in,top=.92in,bottom=.98in]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,microtype}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={A Finite Set with a Nonsemialgebraic Rank-One Convex Hull},pdfauthor={Guy Zyskind}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newcommand{\R}{\mathbb R}
\newcommand{\Q}{\mathbb Q}
\newcommand{\rc}{\mathrm{rc}}

\newcommand{\pa}[1]{\par\medskip\noindent\textbf{#1.}\enspace}
\newcommand{\Raita}{Rai\c{t}\u{a}}
\numberwithin{equation}{section}
\title{\bfseries\fontsize{17}{20}\selectfont A Finite Set with a Nonsemialgebraic\\[2pt]Rank-One Convex Hull}
\author{Guy Zyskind\\[-1pt]\normalsize University of Miami\\[-1pt]
\normalsize\href{mailto:guyzyskind@miami.edu}{\texttt{guyzyskind@miami.edu}}}
\date{}
\IfFileExists{lmmi5.pfb}{}{\DeclareMathSizes{10}{10}{7}{6}\DeclareMathSizes{10.95}{10.95}{8}{6}\DeclareMathSizes{9}{9}{7}{6}}
\DeclareMathSizes{17}{14}{10.95}{9}
\begin{document}
\pagenumbering{roman}
\maketitle
\thispagestyle{plain}
\vspace{0.25em}
\begingroup
\renewenvironment{abstract}{\begin{center}\bfseries Abstract\end{center}
  \begin{list}{}{\setlength{\leftmargin}{1.1em}\setlength{\rightmargin}{1.1em}
                 \setlength{\listparindent}{1.3em}\setlength{\parsep}{0pt}}
  \item\relax}{\end{list}}
\begin{abstract}
We construct a set of 24 rational $2\times13$ matrices whose
rank-one convex hull is not semialgebraic. This disproves a
conjecture of Sturmfels recorded by Meroni and \Raita.
We first give the example with fifteen columns, then remove
two columns by an affine projection.

On an affine slice, a matrix belongs to the hull exactly when the
orbit of a four-dimensional linear map stays in a simplex.
Two midpoint identities on rank-one lines give one implication.
For the converse, we use linear combinations of minors and a
localization argument to deduce one inequality for each iterate.
Along a parabola, these inequalities exclude disjoint intervals
centered at successive powers of one half. Consequently the hull
is not definable in any o-minimal expansion of the real field.

For a different fixed set of $1{,}344$ rational $2\times189$ matrices
we derive a computational obstruction. No algorithm can accept
exactly the rational points in its rank-one convex hull, even if
allowed to run forever on nonmembers.
\end{abstract}
\endgroup
\clearpage
\section*{Statement on AI Use}
\pdfbookmark[1]{Statement on AI Use}{ai-use}
The author directed a study of open problems in secure computation
with OpenAI's Codex. He requested independent checks of the proposed
results and asked that the geometric consequence discovered during
this review be developed into a separate paper with a formal proof.

OpenAI's GPT-6.3 Astra proposed a construction with three cyclic
levels for a problem in secure computation. Codex adapted that idea
to rank-one convexity, found the linear map and parabola, and
developed the localization proof and the reduction to thirteen
columns. Separate Codex agents checked the argument. Codex wrote
the manuscript and formalized both the fifteen-column example
and its projection in Lean. Codex formalized the fixed-hull
reduction in the companion paper.

\clearpage
\pagenumbering{arabic}
\section{Introduction}

Is the rank-one convex hull of every finite set of matrices
semialgebraic? Sturmfels proposed this conjecture, recorded by
Meroni~\cite[Conjecture~2]{M23} and by Meroni and
\Raita~\cite[Conjecture~1.3]{MR}. We give a counterexample.

A function $g\colon\R^{m\times d}\to\R$ is \emph{rank-one convex}
if $t\mapsto g(A+tD)$ is convex on $\R$ for every $A$ and every
$D$ of rank one. For a nonempty finite set $K\subset\R^{m\times d}$
its \emph{rank-one convex hull} is
\[
 K^{\rc}=\bigl\{Z\in\R^{m\times d}\mid
    g(Z)\le\max_{A\in K}g(A)\ \text{for every rank-one convex }g\bigr\}.
\]
This is the functional hull of~\cite[Definitions~1.1 and~1.2]{MR}.
A semialgebraic set is a finite Boolean combination of polynomial
inequalities. We allow arbitrary real coefficients.

For diagonal matrices the hull of a finite set is a finite union of
boxes~\cite[Corollary~3.2]{MP}. Angulo and Garc\'ia-Guti\'errez
proved a finite description by polygons and prisms for separate
convexity in two blocks of dimensions two and
one~\cite[Theorem~1.1]{AG}. Meroni and \Raita\
proved semialgebraicity for all finite sets of triangular
$2\times2$ matrices, using polynomials of degree at most
two~\cite[Theorem~1.4]{MR}.

\begin{theorem}\label{thm:main}
There exist $24$ distinct matrices forming a set
$K\subset\Q^{2\times15}$ and a quadratic polynomial map
$Z\colon\R\to\R^{2\times15}$ such that,
for $0<t<1/4$,
\begin{equation}\label{eq:gaps}
  Z(t)\in K^{\rc}
  \quad\Longleftrightarrow\quad
  t\notin\bigcup_{n=0}^\infty
     \left(\tfrac34\,2^{-n},\tfrac54\,2^{-n}\right).
\end{equation}
In particular, $K^{\rc}$ is not semialgebraic.
\end{theorem}

The same statement holds in $\R^{2\times13}$. Neither hull is
definable in any o-minimal expansion of the real field, even with
parameters. We prove these consequences in Section~\ref{sec:consequences}.
The example leaves open the case of arbitrary $2\times2$ matrices.
In Section~\ref{sec:recognition} we turn to rational point membership
for another finite set. We use the multiple successors of the
construction in \cite{PS} to encode all words of an automaton.

\pa{Proof idea}
The two rows have disjoint supports. Within this subspace a
rank-one segment changes only one row. At the points we test,
the first row stores a vector $b$ in one of three blocks and the
second row records which block is in use. We choose the 24 matrices
so that two successive
midpoint identities relate the point for $b$ to the point for $Mb$
in the next block. If the entire orbit stays in the simplex, any
rank-one convex function separating the initial point from $K$ would
grow without bound along the orbit.

The converse has to rule out every other way the initial point might
enter the hull. For this we test a single linear inequality on $Mb$.
A linear combination of minors carries the test to a boundary
where only the next block can remain. We can thus propagate a
violation of an inequality for $M^{n+1}b$ to a violation at step
$n$ for another point in the hull. The choice of this point may
depend on the inequality. Induction recovers all the orbit
constraints.

\pa{Related work}
The lamination hull is obtained by repeatedly joining pairs whose
difference has rank one, allowing any finite number of steps.
Kol\'a\v r~\cite[Example~2.4]{Kolar} used disjoint row supports
and repeated halving to produce a nonclosed lamination hull from
a compact infinite set. Harris~\cite[Theorem~2.2]{Harris} obtained
nonclosed lamination hulls already for five triangular or five
symmetric $2\times2$ matrices. Nonclosedness is compatible with
semialgebraicity. In the triangular case the functional hull is
semialgebraic by the result of Meroni and \Raita\ above.

More generally, directional convexity prescribes a cone of allowed
line directions. Meroni~\cite[Conjecture~34]{M26} conjectured that
some such cones admit finite sets with nonsemialgebraic functional
hulls. Theorem~\ref{thm:main} gives an example for the rank-one cone.
The case of three planes through a common line proposed
in~\cite{M26} is a different question.

\section{The points and the orbit criterion}\label{sec:points}

Write
\[
 \Delta=\left\{b\in\R^4\mid b_j\ge0\text{ for all }j,\
                                      \sum_{j=1}^4 b_j=1\right\}.
\]
We use the linear map
\begin{equation}\label{eq:M}
 M(v,w,u,s)=\left(\frac v2,\frac w4,\
                  u+\frac v2-\frac{3w}4,\ s+\frac{3w}2\right).
\end{equation}
It preserves the coordinate sum. The first two coordinates decay
at different rates. Their contributions to the third coordinate will
give the linear and quadratic terms in $2^{-n}$ that determine
the gaps in~\eqref{eq:gaps}.

Index three blocks by $i\in\mathbb Z/3\mathbb Z$. Throughout, put
$k=i+1$ and $h=i+2$ when $i$ is fixed. Write $x^i\in\R^4$ for
block $i$ of $x\in\R^{12}$ and $E_i b$ for the vector with $b$
in block $i$ and zeros elsewhere. Let $e_i$ and $f_j$ denote the
standard basis vectors of $\R^3$ and $\R^4$, respectively.
We identify a pair $(x,y)\in\R^{12}\times\R^3$ with the matrix
\[
 \iota(x,y)=
 \begin{pmatrix}
    x^\top&0_{1\times3}\\
    0_{1\times12}&y^\top
 \end{pmatrix}.
\]
The restriction of a rank-one convex function to this subspace is
convex in each vector separately. Indeed, fixing one vector leaves
at most one nonzero row in any difference.

For each $i$ and each $1\le j\le4$ take the two matrices
\begin{equation}\label{eq:wells}
 A_{ij}=(2E_i f_j-E_k M f_j,e_i),\qquad
 B_{ij}=(E_k f_j,2e_i-e_k).
\end{equation}
Let $K$ consist of these matrices and write $H=K^{\rc}$.
All entries are rational. The second row determines the family
and $i$. In the first row, block $i$ of $A_{ij}$ or block $k$ of
$B_{ij}$ determines $j$. Thus $|K|=24$.

\begin{proposition}[Orbit criterion]\label{prop:orbit}
For $i\in\mathbb Z/3\mathbb Z$ and $b\in\R^4$, put
$S_i(b)=(E_i b,e_i)$. Then
\begin{equation}\label{eq:orbit}
 S_i(b)\in H
 \quad\Longleftrightarrow\quad M^n b\in\Delta
                  \quad\text{for all integers }n\ge0 .
\end{equation}
\end{proposition}

\begin{proof}[Proof of sufficiency]
Let $g$ be a rank-one convex function. Subtracting its maximum on
$K$, we may assume $g\le0$ there. Suppose $b,Mb\in\Delta$. The
averages
\[
 A=\sum_j b_j A_{ij}=(2E_i b-E_k Mb,e_i),\qquad
 B=\sum_j (Mb)_j B_{ij}=(E_k Mb,2e_i-e_k)
\]
each have $g$-value at most zero, since the second row is fixed in
each average. Now put $C=(E_k Mb,e_i)$. We have
\[
 C=\tfrac12\bigl(B+S_k(Mb)\bigr),\qquad
 S_i(b)=\tfrac12(A+C).
\]
The first midpoint fixes the first row and the second fixes the
second row. The two convexity inequalities give
\begin{equation}\label{eq:amplify}
 4g(S_i(b))\le 2g(A)+g(B)+g(S_k(Mb))\le g(S_k(Mb)).
\end{equation}
If $M^n b\in\Delta$ for all $n$, iteration gives
\[
 4^n g(S_i(b))\le g(S_{i+n}(M^n b))\le \max_{a,j} g(S_a(f_j)).
\]
The last inequality follows by convexity in the first row. The
right side is finite and independent of $n$, so $g(S_i(b))\le0$.
\end{proof}

\section{Tests on the ambient matrix space}\label{sec:tests}

To prove necessity, we will use information about the matrices of
$K$ on one side of a hyperplane. Products of positive parts give
inequalities on the same side inside $H$. A localization argument
then carries those inequalities to a suitable point of the boundary.

A general ambient matrix has the form
\[
 W=\begin{pmatrix}x^\top&p^\top\\q^\top&y^\top\end{pmatrix},
 \qquad x,q\in\R^{12},\quad p,y\in\R^3 .
\]
Every affine equality valid on $K$ holds throughout $H$, by testing
both signs of an affine function. In particular, all $W\in H$ have
$p=q=0$, and we continue to write them as $(x,y)$.

\subsection{Products and minors}

Put $a_+=\max(a,0)$. Products of positive parts in separate blocks
were used together with localization by Kirchheim, M\"uller and
\v Sver\'ak~\cite[Lemma~20 and proof of Proposition~21,
equations~(55)--(58)]{KMS}. We give an explicit extension to the
whole matrix space.

\begin{lemma}\label{lem:product}
Let $\ell$ and $r$ be linear forms on $\R^{12}$ and $\R^3$ and let
$a,b\in\R$. The function
\begin{equation}\label{eq:product}
 W\longmapsto
 (\ell(x)-a)_+(r(y)-b)_+
             +\tfrac12\bigl(\ell(q)^2+r(p)^2\bigr)
\end{equation}
is rank-one convex. In particular, if no point of $K$ satisfies
both $\ell(x)>a$ and $r(y)>b$, then no point of $H$ does.
\end{lemma}

\begin{proof}
Take matrices $W_0,W_1$ whose difference has rank at most one.
Write $W_\lambda=(1-\lambda)W_0+\lambda W_1$ for $0\le\lambda\le1$,
and let $\Delta x=x_1-x_0$, with analogous notation for the other
blocks. Applying $\ell$ and $r$ to the two groups of columns
gives a $2\times2$ difference of rank at most one. Hence
\begin{equation}\label{eq:minor}
 \ell(\Delta x)r(\Delta y)=\ell(\Delta q)r(\Delta p).
\end{equation}
Set $U_\lambda=(\ell(x_\lambda)-a)_+$ and
$V_\lambda=(r(y_\lambda)-b)_+$. Each is nonnegative and convex
in $\lambda$. Multiplying their chord bounds gives
\begin{align*}
 U_\lambda V_\lambda-(1-\lambda)U_0V_0-\lambda U_1V_1
 &\le -\lambda(1-\lambda)(U_1-U_0)(V_1-V_0)\\
 &\le \lambda(1-\lambda)|\ell(\Delta x)r(\Delta y)|\\
 &\le \tfrac12\lambda(1-\lambda)
               \bigl(\ell(\Delta q)^2+r(\Delta p)^2\bigr).
\end{align*}
We used the $1$-Lipschitz property of the positive part, then
\eqref{eq:minor}. The last expression is precisely the chord value
of the quadratic term in~\eqref{eq:product} minus its value at
$W_\lambda$. This proves convexity. Under the hypothesis of the
last assertion, the function vanishes on $K$ and is nonnegative
everywhere, so it vanishes on $H$.
\end{proof}

For any bilinear form $L$ on $\R^{12}\times\R^3$, the function
\begin{equation}\label{eq:extension}
  \widehat L(W)=L(x,y)-L(q,p)
\end{equation}
is a linear combination of $2\times2$ minors. It is affine on every
rank-one line, since the quadratic coefficient of each minor on
such a line is the corresponding minor of the direction matrix.
On our subspace $\widehat L$ agrees with $L$.

\subsection{Reaching a boundary from one side}

We need the following consequence of Kirchheim's locality
theorem~\cite[Proposition~14(i)]{KMS}, also stated
in~\cite[Theorem~2]{Sz}. We include a direct proof. The point
must be approached from the positive side because we will use
inequalities that hold only on that side.

\begin{lemma}\label{lem:boundary}
Fix $i$ and a bilinear form $L$ with $L(x,y)\le0$ on all
$(x,y)\in K$ satisfying $y_i>0$. Suppose $H$ contains a point
$(x_*,y_*)$ with $(y_*)_i>0$ and $L(x_*,y_*)>0$. Then
\[
 \overline{H\cap\{y_i>0\}}\cap\{y_i=0\}
\]
contains a point $(x,y)$ with $L(x,y)>0$.
\end{lemma}

\begin{proof}
First, every real-valued rank-one convex function $f$ is continuous.
It is convex in each scalar entry, so on a cube its values are
bounded above by the maximum $B$ at the vertices. If the center is
$z$, successive midpoint inequalities give
$f(z)\le 2^{-d}\sum_{\sigma} f(z+\sigma u)$,
where $d$ is the number of entries, $\sigma$ ranges over independent
signs and $z+u$ is any point of the cube. All the reflected points
are in the cube. Thus $f(z+u)\ge 2^d f(z)-(2^d-1)B$.
On a concentric cube of half the side length, the one-variable
secant slopes in each entry are bounded in absolute value by the
oscillation on the large cube divided by the distance between
the two boundaries. Changing one entry at a time proves local
Lipschitz continuity. It follows that $H$ is closed. Testing with
the norm shows that $H$ is bounded, hence compact.

Write $D(W)=y_i$ and $c=L(x_*,y_*)/2>0$. We claim that for every
$0<\delta<(y_*)_i$ there is a point of $H$ on $D=\delta$
where $\widehat L\ge c$. Suppose otherwise and put
$G=\widehat L-c$. Then $G<0$ everywhere on $H\cap\{D=\delta\}$.

Call a rank-one convex function valid if it is nonpositive on $K$.
We construct a valid $F$ with $F\ge G$ on the entire hyperplane
$D=\delta$. Choose $R>0$ large enough that $G(W)+\|W\|-R\le0$
on $K$. At every point of
\[
 C=\{W\mid D(W)=\delta,\ \|W\|\le R\}
\]
some valid function strictly exceeds $G$. On $H\cap C$ take zero.
At a point of $C\setminus H$, a valid function is strictly positive
by the definition of $H$, and we can multiply it by a sufficiently
large positive constant. By continuity, strict domination persists
on a neighborhood. Compactness gives a finite subcover of $C$.
Take $F$ to be the maximum of the corresponding functions, zero
and $G(W)+\|W\|-R$. All are valid, and the last term dominates $G$
outside the ball.

Now define
\[
 T(W)=
 \begin{cases}
 \max\{F(W),G(W)\},&D(W)>\delta,\\
 F(W),&D(W)\le\delta .
 \end{cases}
\]
To see that $T$ is rank-one convex, consider a rank-one segment
crossing the plane. The chord between the endpoint values of $T$
dominates $F$ throughout. At the crossing it therefore dominates
$G$ as well. On the part with $D>\delta$ it dominates $G$ by
affinity from the crossing to the endpoint. On segments contained
in either closed half-space, convexity follows from the formula
there, since $F\ge G$ on the plane.

The hypothesis on $L$ makes $T$ valid, but $T(x_*,y_*)\ge c>0$.
This contradicts membership in $H$ and proves the claim.
Choosing $\delta\downarrow0$ and passing to a convergent subsequence
in $H$ gives the required boundary point, with $L\ge c$.
\end{proof}

\section{Forcing the orbit inequalities}\label{sec:necessary}

For $x\in\R^{12}$ let $s_i(x)=\sum_j x^i_j$. Each matrix
in~\eqref{eq:wells} has both row sums equal to one. Thus on $H$
we have
\begin{equation}\label{eq:totals}
 \sum_i s_i(x)=1,\qquad \sum_i y_i=1.
\end{equation}
The separate supports give two further restrictions.

\begin{lemma}\label{lem:restrictions}
For $(x,y)\in H$ and $k=i+1$, $h=i+2$,
\begin{align}
  y_i>0&\quad\Longrightarrow\quad x^i\ge0,\quad x^h=0,
       \label{eq:positive}\\
  s_i(x)>0&\quad\Longrightarrow\quad y_k=0 .
       \label{eq:support}
\end{align}
Vector inequalities are coordinatewise.
\end{lemma}

\begin{proof}
Among the matrices of $K$, precisely the $A_{ij}$ and $B_{ij}$
have $y_i>0$. Their $i$th blocks are $2f_j$ and $0$, respectively,
and both have zero $h$th block. Lemma~\ref{lem:product} excludes
$y_i>0$ together with any negative coordinate of $x^i$ or either
strict sign of any coordinate of $x^h$.

The only matrices of $K$ with $s_i(x)>0$ are $A_{ij}$ and $B_{hj}$.
Indeed, the two nonzero block sums of $A_{ij}$ are $2$ and $-1$,
while $B_{hj}$ has its only nonzero block in position $i$.
For both families $y_k=0$. Apply Lemma~\ref{lem:product} to
$s_i(x)$ and each of $y_k,-y_k$, with both thresholds zero.
\end{proof}

We next transfer the sign of a linear functional to the next block.
This is where we use the specific coefficients in~\eqref{eq:wells}.

\begin{lemma}\label{lem:transfer}
If $S_i(b)\in H$ and a linear form $\ell$ on $\R^4$ satisfies
$\ell(Mb)>0$, there is a $b'\in\R^4$ such that
$S_k(b')\in H$ and $\ell(b')>0$.
\end{lemma}

\begin{proof}
Consider the bilinear form
\begin{equation}\label{eq:transfer}
 L(x,y)=\tfrac14\ell(Mx^i)y_i+\ell(x^k)(y_k+y_i/2).
\end{equation}
At $A_{ij}$ the terms are $\ell(Mf_j)/2$ and $-\ell(Mf_j)/2$.
At $B_{ij}$ we have $x^i=0$ and $y_k+y_i/2=-1+1=0$.
Thus $L$ vanishes on all points of $K$ with $y_i>0$, whereas
$L(S_i(b))=\ell(Mb)/4>0$.

Apply Lemma~\ref{lem:boundary}. The resulting point $(x,y)\in H$
has $y_i=0$ and
\[
 0<L(x,y)=\ell(x^k)y_k.
\]
By~\eqref{eq:positive} and passage to the limit, $x^i\ge0$ and
$x^h=0$. If $s_i(x)>0$, then~\eqref{eq:support} gives $y_k=0$,
which is impossible. Hence $x^i=0$ as well. By~\eqref{eq:totals},
$s_k(x)=1$. Applying~\eqref{eq:support} with $k$ in place of $i$
gives $y_h=0$. The second row now sums to one with only $y_k$
remaining. Thus $y=e_k$, and $b'=x^k$ has the required properties.
\end{proof}

\begin{proof}[Proof of necessity in Proposition~\ref{prop:orbit}]
For every $S_i(b)\in H$, the entries of $b$ sum to one
by~\eqref{eq:totals}, and $M$ preserves this sum. We prove by
induction on $n$, simultaneously for all $i,b$ with $S_i(b)\in H$,
that $M^n b\ge0$. The case $n=0$ follows from~\eqref{eq:positive}.
If $(M^{n+1}b)_j<0$, choose
\[
 \ell(z)=-(M^n z)_j.
\]
Then $\ell(Mb)>0$. Lemma~\ref{lem:transfer} yields $S_k(b')\in H$
with $(M^n b')_j<0$, contradicting the induction hypothesis.
\end{proof}

\section{The quadratic curve}\label{sec:curve}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
We want a coordinate of $M^n b(t)$ to become negative precisely
when $t$ is within $2^{-n}/4$ of $2^{-n}$. For $a=2^{-n}$ the
desired quadratic is
\[
 (t-a)^2-a^2/16=t^2-2ta+\tfrac{15}{16}a^2.
\]
When $a$ is halved, its change is $ta-\tfrac34\cdot\tfrac{15}{16}a^2$.
This is the increment of the third coordinate in~\eqref{eq:M}
if the first two are $2ta$ and $\tfrac{15}{16}a^2$. We divide by
three and use the last coordinate to make the sum one. Set
\begin{equation}\label{eq:curve}
 b(t)=\tfrac13\left(2t,\tfrac{15}{16},\
         t^2-2t+\tfrac{15}{16},\ 3-t^2-\tfrac{30}{16}\right),
 \qquad Z(t)=S_0(b(t)).
\end{equation}
It follows by induction, with $a=2^{-n}$, that
\[
 M^n b(t)=\tfrac13\left(2ta,\tfrac{15}{16}a^2,\
             (t-a)^2-\tfrac1{16}a^2,\ 3-t^2-\tfrac{30}{16}a^2\right).
\]
For $0<t<1/4$, the first, second and fourth coordinates are positive
for every $n\ge0$. The third coordinate is negative exactly on
$(3a/4,5a/4)$. Proposition~\ref{prop:orbit} gives~\eqref{eq:gaps}.

For adjacent centers $a$ and $2a$, the upper endpoint $5a/4$ of
the first gap is below the lower endpoint $3a/2$ of the next.
Thus for all $n\ge3$,
\begin{equation}\label{eq:sequences}
 Z(2^{-n})\notin H,\qquad Z\bigl(\tfrac{11}{8}\,2^{-n}\bigr)\in H .
\end{equation}
Every polynomial in the matrix entries becomes a polynomial in
$t$ along $Z$. Each such polynomial has constant sign for all
sufficiently small $t>0$. Indeed, it either vanishes identically or
is a power of $t$ times a polynomial nonzero at zero. Any finite
Boolean combination of polynomial inequalities therefore has
constant truth value sufficiently close to zero from the right.
This contradicts~\eqref{eq:sequences} for the preimage of $H$.
\end{proof}

\section{Two consequences}\label{sec:consequences}

Both row sums were fixed throughout the construction. We can
therefore remove one coordinate from each group, provided we can
also pull back the ambient rank-one convex tests.

\begin{corollary}\label{cor:projection}
Theorem~\ref{thm:main} holds with $13$ columns in place of $15$.
\end{corollary}

\begin{proof}
Let $P$ delete the last column of each group of $12$ and $3$
columns. To define $J$ on an arbitrary $2\times13$ matrix with
columns $C_1,\ldots,C_{13}$, append to the groups of $11$ and
$2$ columns, respectively, the columns
\[
 \binom10-\sum_{j=1}^{11}C_j,\qquad
 \binom01-C_{12}-C_{13}.
\]
Thus $JP$ fixes every point of $K$ and every $Z(t)$, since the sums
of the columns in the two groups are $(1,0)^\top$ and $(0,1)^\top$.
In particular $P(K)$ consists of $24$ distinct rational matrices.

The linear parts of $P$ and $J$ are right multiplications by fixed
matrices. A rank-one line maps to a rank-one line or a point, so
composition with either map preserves rank-one convexity. Pulling
tests back by $P$ gives $P(K^{\rc})\subseteq P(K)^{\rc}$.
Pulling them back by $J$ gives
$J(P(K)^{\rc})\subseteq (JP(K))^{\rc}=K^{\rc}$. Hence
\[
 PZ(t)\in P(K)^{\rc}\quad\Longleftrightarrow\quad Z(t)\in K^{\rc}.
\]
The quadratic map $PZ$ satisfies the same gap formula. The
polynomial sign argument applies unchanged.
\end{proof}

In the smaller space the two rows still have disjoint supports, of
lengths eleven and two. These are the dimensions of the two blocks
in which one may move separately along rank-one lines.

\begin{corollary}\label{cor:ominimal}
Neither $K^{\rc}$ nor $P(K)^{\rc}$ is definable, even with real
parameters, in any o-minimal expansion of the real field.
\end{corollary}

\begin{proof}
In such a structure polynomial maps are definable. If either hull
were definable, its preimage under the corresponding polynomial
map would be a definable subset of the line. By o-minimality this
set would be a finite union of points and intervals. Membership
would then be constant on some interval $(0,\varepsilon)$,
contrary to~\eqref{eq:sequences}.
\end{proof}

\section{Membership in a fixed hull}\label{sec:recognition}
An infinite sequence of gaps in a polynomial preimage can be quite
easy to describe by an algorithm. To obtain a computational
obstruction we use branching, with one successor for each of six
letters, in place of the single map in Theorem~\ref{thm:main}.

\begin{theorem}\label{thm:membership}
There is a fixed set $K_*$ of $1{,}344$ rational $2\times189$
matrices for which
$K_*^{\rc}\cap\Q^{2\times189}$ is not computably enumerable.
\end{theorem}
\begin{proof}
We detail the reduction from the fixed automaton of
Rote~\cite[Theorem~1(b)]{Rote}. For six fixed transitions on seven
states the input is a rational probability vector $\pi$. It is
undecidable whether a word takes the accepting probability above
$1/7$. Call $\pi$ safe if no word does. We use the convention on
the empty word of \cite{PS}.

Here are the precise facts we use from the matrix construction in
\cite[Appendix B]{PS}. Its graph has three levels of seven vertices.
At each vertex the register has eight coordinates, and there are
seven edges to the next level. The first row of the embedding
contains $21$ blocks of length eight. The second has $21$ tag
coordinates in separate columns. Denote this embedding by
\[
 J(x,y)=\begin{pmatrix}x^\top&0\\0&y^\top\end{pmatrix}.
\]
There are eight fixed rational terminal points for each vertex
and each directed edge, giving $8(21+147)$ distinct matrices.
Let $K_*$ be this set. The synchronized starting point $A(\pi)$
is a rational affine function of $\pi$ in the image of $J$.

For a safe start the splitting construction of \cite{PS} gives
a probability measure on $K_*$ with barycenter $A(\pi)$ satisfying
Jensen's inequality for every rank-one convex function. In
particular $A(\pi)\in K_*^{\rc}$. For the converse use the
necessity direction of the graph construction. On the synchronized
slice the lifted face tests and the rank-one affine minor tests in
\cite[Appendix B]{PS} imply that membership propagates from each
vertex to every successor with its updated register, and forces
the register to remain in its simplex. The encoding of the
automaton makes that condition equivalent to safety. These tests
bound the function at the query by its maximum on $K_*$.
They require no choice of barycentric weights.

Thus membership of the single point $A(\pi)$ is equivalent to
safety. The complement of safety is computably enumerable by
rational evaluation on successive words. A recognizer for the
rational members of $K_*^{\rc}$ would let us run both searches
in parallel and decide the problem.
\end{proof}
Theorem~\ref{thm:membership} concerns the functional hull.
The reduction gives no undecidability assertion for the 24-point
example or for $2\times2$ matrices.

\appendix
\clearpage
\section{Formal verification}\label{sec:verification}

The accompanying file \texttt{Lean/Sturmfels.lean} checks both
examples in Lean 4.36.0 with Mathlib. All names below are in the
namespace \texttt{Sturmfels}. The theorems \texttt{counterexample}
and \texttt{Compression.counterexample13} have no hypotheses.
Each gives the column count, $15$ or $13$ respectively, and a
finite set of $24$ rational matrices with two rows whose rank-one
convex hull is not semialgebraic over $\R$.

\pa{Definitions}
The original column index is the disjoint union of three blocks of four
indices and one block of three. The definition \texttt{rankOneHull}
uses all real-valued functions convex on every line whose direction
has Mathlib matrix rank one. It tests every real upper bound for
the function on the given set. This is equivalent to testing the
maximum on a nonempty finite set. The lemmas
\texttt{linked\_iff\_rank\_le\_one} and \texttt{rc\_iff} relate this
definition to convexity inequalities for endpoints whose difference
is an outer product, including zero. The inductive predicate
\texttt{Semialgebraic} starts with weak sign conditions on
multivariate polynomials in all entries with real coefficients
and closes under binary intersection and complement. These
operations generate finite Boolean combinations.

\pa{Geometry}
The declarations \texttt{wells\_ncard} and \texttt{wells\_rat}
check the count and rationality for~\eqref{eq:wells}.
The proof of \texttt{admissible\_mem} uses \texttt{amplify\_step}
for~\eqref{eq:amplify}. The lemmas \texttt{RC.continuous},
\texttt{Hull.prod}, \texttt{Hull.prod'} and \texttt{Hull.cut}
supply continuity, the product tests and the boundary step.
For a finite set, \texttt{Hull.cut} assumes the two strict signs
and the nonpositivity hypothesis of Lemma~\ref{lem:boundary}.
It returns a point with the required signs and every linear
inequality in the first row valid on the original points with
$y_i>0$. It obtains this point by minimizing $y_i$ on a compact
closure. No locality theorem is assumed.
The proofs \texttt{transfer}, \texttt{necessary} and
\texttt{hull\_iff} yield Proposition~\ref{prop:orbit} for the
specific $M$ in~\eqref{eq:M}.

\pa{The curve}
For $0<t<1/4$, \texttt{curve\_iff} expresses~\eqref{eq:gaps} as
$(t-2^{-n})^2\ge 4^{-n}/16$ for all $n\ge0$.
The lemma \texttt{not\_eventual\_curve} proves that membership
does not stabilize to the right of zero.
The proofs \texttt{Semialgebraic.stable}, \texttt{path\_mem}
and \texttt{hull\_not\_semialgebraic} give the contradiction.

\pa{Projection}
In \texttt{Compression}, the predicates \texttt{hull} and
\texttt{Semi} specialize the definitions to the retained columns.
The lemma \texttt{project\_mem} proves the membership equivalence
for any matrix $A$ satisfying $JP(A)=A$. The proofs
\texttt{fixed\_well} and \texttt{fixed\_path} check that hypothesis
on $K$ and the entire path. The lemma \texttt{preimage} pulls
semialgebraic sets back by $P$ by renaming polynomial variables.

\pa{Dependencies and scope}
Mathlib supplies matrix rank and minors, Jensen's inequality for
finite sums, compactness in finite dimensions and polynomial
factorization at a root. The axiom reports for both examples
list \texttt{propext}, \texttt{Classical.choice} and
\texttt{Quot.sound}. Corollary~\ref{cor:ominimal}
and the comparisons with earlier work
are outside the formalization.

\pa{Fixed hull}
The companion file \texttt{PrivateSampling.lean} in \cite{PS}
imports Mathlib. The proof in \texttt{PrivateSampling.Reduction.Fixed} uses a machine
$A$ satisfying \texttt{Hard}. The existence of such a machine is the
external automaton theorem of Rote. The theorem \texttt{matrix\_hull\_not\_re}
treats rational queries in the two blocks. For the full matrix space
\texttt{slice\_iff} identifies the restriction of the functional hull,
\texttt{readMatrix\_onto} covers every rational matrix, and \texttt{pad\_prim}
proves that insertion of the prescribed zeros is primitive recursive.
The theorems \texttt{ambient\_not\_re} and \texttt{fixed\_matrix\_set} give
non-enumerability with all $378$ entries free, for each ordering
of the coordinates. The latter includes rationality and the count
of $1344$ distinct matrices.

\href{https://github.com/guyz/papers/tree/mpc-v3/2026/mpc/rank-one-hull}{Lean sources and verification guide}.

\end{document}